\documentclass[12pt]{amsart}
\usepackage{amssymb}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\veps}{\varepsilon}
\DeclareMathOperator{\Iso}{Iso}

\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Adi Tcaciuc},
  pdftitle={Compact perturbations of the identity on almost transitive Banach spaces}}
\begin{document}
\baselineskip 16.5pt
\raggedbottom

\title[Compact perturbations of the identity]{Compact perturbations of the identity\\
on almost transitive Banach spaces}
\author[A.~Tcaciuc]{Adi Tcaciuc}
\address{Department of Mathematics and Statistics, MacEwan University,\newline
10700--104 Avenue NW, Edmonton, Alberta T5J 4S2, Canada}
\email{\href{mailto:tcaciuca@macewan.ca}{tcaciuca@macewan.ca}}
\date{}
\subjclass[2020]{Primary 46B04, 46C15. Secondary 46B20, 47B07}
\keywords{Almost transitive norm, asymptotic transitivity, compact operator,
Mazur's rotation problem, Opial condition, Daugavetian index}

\begin{abstract}
We prove that an infinite-dimensional almost transitive Banach space
$X$ is linearly isometric to a Hilbert space if and only if
$\|I-K\|=1$ for some nonzero compact operator $K$ on $X$.
This answers two questions of Cabello S\'anchez. If the norm of $X$
is not induced by an inner product, we establish the quantitative
estimate $\|I-K\|\geq 1+c_X\|K\|$ for every compact operator $K$
on $X$, where $c_X>0$. The results
hold more generally for asymptotically transitive spaces and follow
from an extension of a theorem of Talponen.
\end{abstract}
\maketitle

\section{Introduction}

Throughout the paper, $X$ denotes an infinite-dimensional real or
complex Banach space with closed unit ball $B_X$ and unit sphere $S_X$.
Write $G=\Iso(X)$ for the group of surjective
linear isometries of $X$. The norm is \emph{transitive} if $Gx=S_X$
for every $x\in S_X$, and \emph{almost transitive} if $Gx$ is dense in
$S_X$ for every $x\in S_X$. All subspaces are assumed closed unless otherwise
specified.

Mazur's rotation problem asks whether every separable Banach space
with a transitive norm is linearly isometric to a Hilbert space.
The spaces $L_p[0,1]$, $1\le p<\infty$, $p\ne2$, show that almost
transitivity alone does not suffice. We refer the reader to the survey
of Cabello S\'anchez, Ferenczi and Randrianantoanina \cite{CFR}.

We denote by $\B(X)$ and $\K(X)$ the spaces of bounded and compact
linear operators on $X$, respectively.

For every $K\in\K(X)$ we have $\|I-K\|\ge1$, since otherwise
$K$ would be invertible. Consequently,
$$
             \operatorname{dist}(I,\K(X))=1,
$$
and the zero operator is always a best compact approximation to the
identity. A natural question is whether this best approximation is
unique. Benyamini and Lin \cite{BL} proved that this is the case for
$L_p[0,1]$, $1<p<\infty$, $p\ne2$.
If $X$ is a Hilbert space, every rank-one orthogonal projection $P$
satisfies $\|I-P\|=1$.

Our first result shows that, among almost transitive Banach spaces,
failure of uniqueness characterizes Hilbert spaces.

\pagebreak
\begin{theorem}\label{main}
An almost transitive Banach space $X$ is linearly isometric to a
Hilbert space if and only if some nonzero $K\in\K(X)$ satisfies
$$
                           \|I-K\|=1.
$$
\end{theorem}

Cabello S\'anchez \cite[Problem~5.5]{CFR} asked whether an almost
transitive space must be Hilbertian if it contains a $1$-complemented
subspace of finite codimension greater than one.
If $P$ is a projection of norm one
onto such a subspace, then $K=I-P$ is nonzero and has finite rank,
since its range is $\ker P$. Moreover, $\|I-K\|=\|P\|=1$.

Cabello S\'anchez also asked whether an almost transitive Banach
space admitting a nontrivial finite-dimensional isometry must be
Hilbertian (see \cite[Problem~5.4]{CFR} and, earlier,
\cite[Problem~8.9]{FR}). An isometry $U\in G$ is called
\emph{finite-dimensional} if $I-U$ has finite rank, or equivalently,
if $U$ fixes pointwise a subspace of finite codimension.
If $U\ne I$
is such an isometry, then $K=I-U$ is a nonzero compact operator
and $\|I-K\|=\|U\|=1$.

Thus Theorem~\ref{main} gives an affirmative answer to both questions.
In fact, in each case $X$ is linearly isometric to a Hilbert space.

The case where $I-U$ has
rank one was settled by Skorik and Zaidenberg for real spaces and by
Cabello S\'anchez for complex spaces (see \cite[Theorems~2.16
and~2.17]{BGR}). An affirmative answer under the weaker assumption
of convex transitivity is reported in \cite[Theorem~1.1]{Ta}.
Recall that $X$ is \emph{convex-transitive} if the closed convex hull
of $Gx$ is $B_X$ for every $x\in S_X$.

In fact, Theorem~\ref{main} shows that in Problem~5.4 it suffices
to assume that $U\ne I$ is a contraction and that $I-U$ is compact.

We prove a quantitative version of Theorem~\ref{main} for
asymptotically transitive spaces. Following Talponen \cite{T},
we say that $X$ is \emph{asymptotically transitive} if for every
$x,y\in S_X$ and every $\veps>0$ there is an isomorphism $T$ of $X$
onto itself such that
$$
                Tx=y,\qquad \max\{\|T\|,\|T^{-1}\|\}\le1+\veps.
$$
Every almost transitive space is asymptotically transitive
\cite[Remark~2.2(ii)]{T}.

For a subspace $Z$ of $X$ let $J_Z:Z\to X$ be the inclusion and
denote by $\K(Z,X)$ the space of compact operators from $Z$ into $X$.

\begin{theorem}\label{gap}
Let $X$ be an asymptotically transitive Banach space which is not
linearly isometric to a Hilbert space. There exists
$c_X>0$ such that for every subspace $Z$ of finite codimension in
$X$ we have
\begin{equation}\label{linear}
                \|J_Z-K\|\ge1+c_X\|K\|\qquad(K\in\K(Z,X)).
\end{equation}
\end{theorem}

The assumption that $Z$ has finite codimension cannot be omitted
(see Example~\ref{ex:codimension}).

\pagebreak[3]
Recall that a subspace is \emph{$\lambda$-complemented} if it is the
range of a projection of norm at most $\lambda$. Randrianantoanina
\cite[Theorem~1.1]{R} proved that a real almost transitive Banach
space of dimension at least three which contains a $1$-complemented
hyperplane is linearly isometric to a Hilbert space. Talponen
\cite[Theorem~2.3]{T} proved that in a real asymptotically transitive
space it suffices to have a $(1+\veps)$-complemented hyperplane for
every $\veps>0$. We allow the domain of the projection to have finite
codimension, with no bound on the codimension as $\veps\downarrow0$.

\begin{theorem}\label{geometric}
Let $X$ be an asymptotically transitive space.\newline
The following are equivalent.
\begin{enumerate}
\item $X$ is linearly isometric to a Hilbert space.
\item For every $\veps>0$ some subspace $Z$ of finite codimension in
$X$ has a hyperplane which is $(1+\veps)$-complemented in $Z$.
\item For every $0<\veps<1$ there exist $x\in S_X$ and a subspace
$Y$ of finite codimension in $X$ such that
\begin{equation}\label{orth}
     \|y+tx\|\ge (1-\veps)\|y\|
                 \qquad(y\in Y,\ t\ \text{a scalar}).
\end{equation}
\end{enumerate}
\end{theorem}

The key observation is that, without any transitivity assumption on
$X$, the failure of condition (iii) of Theorem~\ref{geometric}
implies that \eqref{linear} holds for some $c_X>0$.

The paper is organized as follows. In Section~\ref{operators} we use
this observation to deduce Theorems~\ref{main} and~\ref{gap} from
Theorem~\ref{geometric}. Sections~\ref{finite}--\ref{rotations}
are devoted to the proof of Theorem~\ref{geometric}. In
Section~\ref{finite} we reduce the problem to the case of real almost
transitive spaces and determine the type and cotype indices. In
Section~\ref{reflex} we establish reflexivity, and in
Section~\ref{rotations} we prove the parallelogram identity.
In Subsection~\ref{compactops} we give further consequences of
Theorem~\ref{gap} for compact operators. In Subsection~\ref{opialsec}
we relate condition (iii) of Theorem~\ref{geometric} to the non-strict
Opial condition and obtain a partial answer to Problem~5.13 of
\cite{CFR} concerning Kalton's property $(M)$.

\section{Compact perturbations of inclusions}\label{operators}

We first establish the elementary implications in Theorem~\ref{geometric}.
Clearly, (i) implies (ii). We show that (ii) and (iii) are equivalent
in any Banach space. Indeed, if $P$ is a projection as in (ii), take $Y=PZ$ and
$x\in S_{\ker P}$. Then $\|y\|\le(1+\veps)\|y+tx\|$ for $y\in Y$.
Conversely, \eqref{orth} implies that $x\notin Y$ and the projection
of $Y\oplus\operatorname{span}\{x\}$ onto $Y$ along $x$ has norm at
most $(1-\veps)^{-1}$.

It remains to prove that (iii) implies (i). We do this in
Sections~\ref{finite}--\ref{rotations}.

\newpage
\begin{proof}[Proof of Theorem~\ref{gap}]
Since $X$ is not isometric to a Hilbert space, condition (iii) of
Theorem~\ref{geometric} fails. Consequently, there exists $0<\veps<1$
such that for every $x\in S_X$ and every subspace $Y$ of finite
codimension in $X$ there exist $y\in S_Y$ and a scalar $t$ such that
\begin{equation}\label{drop}
                       \|y+tx\|<1-\veps.
\end{equation}
Let $Z$ be of finite codimension in $X$ and let $0\ne K\in\K(Z,X)$.
Fix $z\in S_Z$ such that $a=\|Kz\|>0$ and put $x=Kz/a$. Given
$\eta>0$, we can find a subspace $Y$ of finite codimension in $Z$
such that $\|K|_Y\|\le\eta$. Indeed, take for $Y$ the intersection
of the kernels of the functionals in a finite $\eta$-net in
$K^*B_{X^*}$. Since $Y$ has finite codimension in $X$ as well,
choose $y$ and $t$ as in \eqref{drop}. Note that $|t|<2$. Put
$$
       v=y+\frac{\veps t}{8}z,\qquad
       Kv=Ky+\frac{\veps a}{8}tx.
$$
Since $\|v-y\|\le\veps/4$, we have
$$
 1-\veps/4\le\|v\|\le 1+\veps/4,\qquad
 \|v+tx\|\le 1-3\veps/4\le\|v\|-\veps/2.
$$
Thus, for every $s\ge0$,
\begin{align*}
\|v-stx\| &= \|(1+s)v-s(v+tx)\|\\
          &\ge (1+s)\|v\|-s\|v+tx\|\\
          &\ge \|v\|+\frac{s\veps}{2}.
\end{align*}
Taking $s=\veps a/8$, we obtain
\begin{align*}
 \|(J_Z-K)v\|
 &\ge\left\|v-\frac{\veps a}{8}tx\right\|-\|Ky\|\\
 &\ge\|v\|+\frac{\veps^2a}{16}-\eta .
\end{align*}
Since $\|J_Z-K\|\ge1$ and $\|v\|\le5/4$, we obtain
$$
   \frac54(\|J_Z-K\|-1)
   \ge (\|J_Z-K\|-1)\|v\|
   \ge \frac{\veps^2}{16}\|Kz\|-\eta.
$$
Letting $\eta\downarrow0$ and taking the supremum over $z\in S_Z$
gives \eqref{linear} with $c_X=\veps^2/20$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
If $X$ is a Hilbert space, take for $K$ an orthogonal projection of
rank one. The converse follows from Theorem~\ref{gap} with $Z=X$.
The same proof applies when $X$ is asymptotically transitive.
\end{proof}

\newpage
\begin{example}\label{ex:codimension}
The assumption that $Z$ has finite codimension in Theorem~\ref{gap}
cannot be omitted, even if $Z$ is $1$-complemented in $X$.

Let $X=L_4[0,1]$ and let $(A_n)_{n\ge1}$ be a measurable partition
of $[0,1]$ into sets of positive measure. Let $Z$ be the closed linear span
of $e_n=|A_n|^{-1/4}\mathbf 1_{A_n}$. Then $Z$ is linearly isometric
to $\ell_4$, since
$$
   \Big\|\sum_n a_n e_n\Big\|_4^4=\sum_n|a_n|^4
$$
for every finitely supported sequence $(a_n)$. Averaging on each
$A_n$ defines a norm-one projection onto $Z$. Its kernel contains
all functions supported on $A_1$ with integral zero and is therefore
infinite dimensional. Thus $Z$ has infinite codimension in $X$.

Let $P$ be the first coordinate projection on $Z$. Since
$\|P\|=\|I_Z-P\|=1$, the rank-one operator $K=J_ZP$ satisfies
$$
                  \|K\|=\|J_Z-K\|=1.
$$
\end{example}

\section{Finite representability, type and cotype}\label{finite}

We first reduce the proof of (iii) $\Rightarrow$ (i) in
Theorem~\ref{geometric} to the case of real almost transitive spaces.
Since it suffices to establish the parallelogram identity, we may
assume that $X$ is real. Indeed, passing to the underlying real space
preserves asymptotic transitivity, and (iii) continues to hold since
every subspace of finite complex codimension has finite real codimension.

Let $\mathcal U$ be a free ultrafilter on $\N$. Since $X$ is
asymptotically transitive, its ultrapower $X_{\mathcal U}$ is
transitive \cite[Comment~(1) following Fact~1.6]{CFR}. We identify
$X$ with the subspace of $X_{\mathcal U}$ consisting of constant
sequences.

We claim that $X_{\mathcal U}$ also satisfies (iii). Fix
$0<\veps<1$ and choose $x,Y$ as in (iii). Write $X=Y\oplus F$,
where $F$ is finite dimensional. Then
$$
              X_{\mathcal U}=Y_{\mathcal U}\oplus F,
$$
since every bounded sequence in $F$ has a norm limit along
$\mathcal U$. Taking ultralimits in \eqref{orth} gives
$$
       \|y+tx\|\geq(1-\veps)\|y\|
            \qquad(y\in Y_{\mathcal U},\ t\in\R).
$$
Thus $X_{\mathcal U}$ satisfies (iii). Since $X$ embeds isometrically
into $X_{\mathcal U}$, the reduction follows.

Throughout the rest of this section and Sections~\ref{reflex}
and~\ref{rotations}, $X$ is a real almost transitive space
satisfying (iii) of Theorem~\ref{geometric}.

Recall that a Banach space $Z$ is \emph{finitely representable} in $X$
if for every finite-dimensional subspace $F$ of $Z$ and every $\eta>0$
there exists a linear map $V:F\to X$ such that
$$
              \|y\|\le\|Vy\|\le(1+\eta)\|y\|\qquad(y\in F).
$$
Equivalently, there exists an embedding $V:F\to X$ with distortion
$\|V\|\|V^{-1}\|\leq 1+\eta$.

In checking finite representability it suffices to consider
finite-dimensional subspaces of a fixed dense linear subspace of $Z$.
Indeed, by approximating the vectors of a basis, we can embed any
finite-dimensional subspace of $Z$ into the dense subspace with
distortion arbitrarily close to one.

We next show that \eqref{orth} holds in every space finitely
representable in $X$, with an arbitrarily prescribed direction
and a uniform bound on the codimension.

\enlargethispage{\baselineskip}
\begin{lemma}\label{estimatelemma}
For every $0<\veps<1$ there exists an integer $r$ such that, for
every Banach space $Z$ finitely representable in $X$ and every
$w\in Z$, there is a subspace $W$ of $Z$ of codimension at most $r$
satisfying
\begin{equation}\label{estimate}
       \|y+tw\|\geq(1-\veps)\|y\|
                   \qquad(y\in W,\ t\in\R).
\end{equation}
In particular, for every bounded weakly null net $(y_\alpha)$ in $Z$
and every $w\in Z$,
\begin{equation}\label{opial}
       \liminf_\alpha\|y_\alpha\|\le\liminf_\alpha\|y_\alpha+w\|.
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<\veps<1$ and choose $x,Y$ as in \eqref{orth}. Put
$r=\operatorname{codim}Y$ and let $Q:X\to X/Y$ be the quotient map.
By \eqref{orth} and the triangle inequality,
$$
 (1-\veps)\|u\|\leq\|u+tx\|+2\|Qu\|
                        \qquad(u\in X,\ t\in\R).
$$

Let $Z$ be finitely representable in $X$. The case $w=0$ is
immediate, so by homogeneity we may assume that $w\in S_Z$.
For each finite-dimensional subspace $F$ of $Z$ containing $w$
and each $n\geq1$, choose $V_{F,n}:F\to X$ such that
$$
 \|y\|\leq\|V_{F,n}y\|\leq(1+1/n)\|y\|
                        \qquad(y\in F).
$$
By almost transitivity, composing $V_{F,n}$ with a suitable
surjective linear isometry of $X$, we may also assume that
$$
                  \|V_{F,n}w-x\|<2/n.
$$

Direct the pairs $(F,n)$ by inclusion and increasing $n$. Since
$X/Y$ is finite dimensional, we may pass to a subnet along which
$QV_{F,n}$ converges pointwise on $Z$ to a linear contraction
$A:Z\to X/Y$. Indeed, extending the maps by zero outside $F$,
we obtain a net in the compact space
$$
                  \prod_{y\in Z}2\|y\|B_{X/Y}.
$$
The limit is linear since every finite-dimensional subspace of $Z$
is eventually contained in $F$, and it is contractive since
$\|QV_{F,n}\|\leq1+1/n$ on $F$.

Applying the first inequality of the proof to $V_{F,n}y$ and using
$\|V_{F,n}y+tx\|\to\|y+tw\|$, we obtain
$$
 (1-\veps)\|y\|\leq\|y+tw\|+2\|Ay\|
                        \qquad(y\in Z,\ t\in\R).
$$
Taking $W=\ker A$ proves \eqref{estimate}, since
$\operatorname{codim}W\leq r$. Finally, if $y_\alpha$ converges
weakly to zero, then $\|Ay_\alpha\|\to0$. Taking lower limits
with $t=1$ and letting $\veps$ decrease to zero gives \eqref{opial}.
\end{proof}

For sequences, \eqref{opial} is the non-strict Opial condition
(see Subsection~\ref{opialsec}). We shall use the version for nets
in Section~\ref{rotations}. The uniform bound on the codimension
in \eqref{estimate} will be essential in the next lemma and in the
proof of reflexivity in Section~\ref{reflex}.

For $1\le s<\infty$ and a normed space $E$, we denote by $\ell_s^n(E)$
the space $E^n$ with norm $(\sum_{j=1}^n\|u_j\|^s)^{1/s}$, and by
$\ell_\infty^n(E)$ the same space with the maximum norm. We omit $E$
when $E=\R$.

We shall use the next lemma first with $E=\R$ to determine the type
and cotype indices of $X$, and then in Section~\ref{rotations} with
$E$ two-dimensional to establish the parallelogram identity.

\begin{lemma}\label{triplelemma}
Let $E\ne\{0\}$ be a finite-dimensional normed space and let
$1\le s\le\infty$. If $\ell_s^n(E)$ is finitely representable in $X$
for every $n$, then $s=2$ and $E$ is linearly isometric to a Hilbert
space.
\end{lemma}
\begin{proof}
Suppose first that $s<\infty$. We show that if $u_1,u_2,u_3\in E$
and $u_1+u_2+u_3=0$, then
\begin{equation}\label{triple}
        \sum_{i=1}^3\|u_i\|^s\le\sum_{i=1}^3\|u_i+w\|^s
                            \qquad(w\in E).
\end{equation}
Fix $w\in E$ and denote the left and right sides of \eqref{triple}
by $A$ and $B$, respectively. Let $C$ be the convex hull of the
three cyclic permutations of $(u_1,u_2,u_3)$. Since their average
is zero, $0\in C$.

Fix $0<\veps<1$ and let $r$ be given by Lemma~\ref{estimatelemma}.
For $m>r$ put $Z=\ell_s^{3m}(E)$ and $\mathbf w=(w,\ldots,w)\in Z$.
By \eqref{estimate} there is a subspace $W$ of $Z$ of codimension
at most $r$ such that
$$
          (1-\veps)\|y\|\leq\|y+\mathbf w\|\qquad(y\in W).
$$

Take an extreme point $y$ of the nonempty compact convex set
$C^m\cap W$. All but at most $r$ of its blocks are extreme points
of $C$. Indeed, otherwise we could perturb $r+1$ distinct blocks
independently in both directions within $C$. Some nonzero linear
combination of the resulting perturbations belongs to $W$.
Adding and subtracting a sufficiently small multiple of this
combination would contradict the extremality of $y$.

Each extreme block contributes $A$ to $\|y\|^s$, while by convexity
every block contributes at most $B$ to $\|y+\mathbf w\|^s$. Thus
$$
 (1-\veps)^s(m-r)A\leq(1-\veps)^s\|y\|^s
                    \leq\|y+\mathbf w\|^s\leq mB.
$$
Dividing by $m$, letting $m\to\infty$ and then letting $\veps$
decrease to zero gives \eqref{triple}.

For $u\in S_E$ apply \eqref{triple} to $u,u,-2u$ and $w=tu$. Then
$t\mapsto 2|1+t|^s+|-2+t|^s$ has a minimum at zero. Its derivative
there is $s(2-2^{s-1})$, so $s=2$.

\pagebreak[3]
Fix $u,v\in E$ and put
$$
          f(t)=\|u+tv\|^2+\|u-tv\|^2-2t^2\|v\|^2
                       \qquad(t\in\R).
$$
Applying \eqref{triple} to $u+av,-u+av,-2av$, with $w=(b-a)v$,
and simplifying, we obtain
$$
                     f(a)-f(b)\leq3(b-a)^2\|v\|^2.
$$
Interchanging $a$ and $b$ gives
$$
                    |f(a)-f(b)|\leq3(b-a)^2\|v\|^2.
$$
Thus $f$ is differentiable with derivative zero everywhere.
In particular, $f(1)=f(0)$, which gives
$$
        \|u+v\|^2+\|u-v\|^2=2\|u\|^2+2\|v\|^2.
$$
The conclusion follows by polarization.

Finally, the case $s=\infty$ is impossible. Indeed,
$\ell_\infty^{2^n}(E)$ contains an isometric copy of $\ell_1^n$,
as is seen by taking all signed sums of the coordinates and
multiplying by a fixed unit vector in $E$. This contradicts the
case $s=1$ already proved, with $E=\R$.
\end{proof}

Let $(\epsilon_i)$ be independent random variables taking the values
$1$ and $-1$ with equal probabilities. For $1\le p\le2\le q<\infty$,
consider the inequalities
\begin{equation}\label{type}
 \frac1{D_q}\Big(\sum_i\|v_i\|^q\Big)^{1/q}
 \le \left(\E\Big\|\sum_i\epsilon_i v_i\Big\|^2\right)^{1/2}
 \le T_p\Big(\sum_i\|v_i\|^p\Big)^{1/p}.
\end{equation}
Recall that a Banach space $Z$ has \emph{type} $p$ if the right-hand
inequality holds for some $T_p$ and every finite family $(v_i)$ in $Z$.
Similarly, $Z$ has \emph{cotype} $q$ if the left-hand inequality holds
for some $D_q$ and every such family.

We denote by $p_X$ the supremum of the types of $X$ and by $q_X$
the infimum of its cotypes, with $q_X=\infty$ if $X$ has no finite
cotype.

\enlargethispage{\baselineskip}
\begin{proposition}\label{indices}
We have $p_X=q_X=2$. For every $1<p<2<q<\infty$ there exist
constants $T_p$ and $D_q$ such that \eqref{type} holds in every
Banach space finitely representable in $X$.
\end{proposition}
\begin{proof}
By the Maurey--Pisier theorem \cite[Theorem~2.3]{MP}, both
$\ell_{p_X}^n$ and $\ell_{q_X}^n$ are finitely representable in $X$
for every $n$. Lemma~\ref{triplelemma} with $E=\R$ gives $p_X=q_X=2$.

By monotonicity of the $\ell_r$ norms, \eqref{type} holds in $X$
for every $1<p<2<q<\infty$. If $Z$ is finitely representable in $X$,
embedding the span of the $v_i$ into $X$ with distortion at most
$1+\eta$ gives \eqref{type} in $Z$ with constants $(1+\eta)T_p$
and $(1+\eta)D_q$. Letting $\eta$ decrease to zero completes the proof.
\end{proof}

Thus $X$ is a \emph{near Hilbert space} in the terminology of
\cite[following Problem~5.11]{CFR}.

In Section~\ref{reflex} we shall use only the cotype estimate in
\eqref{type} for some $q<\infty$. In Section~\ref{rotations} we shall
use both estimates with $p<2<q$ arbitrarily close to two. We need
neither type two nor cotype two.

\newpage
\section{Reflexivity}\label{reflex}

We shall use reflexivity in Lemma~\ref{null} to obtain a net
$(g_\alpha)$ of isometries such that both $g_\alpha$ and
$g_\alpha^{-1}$ converge to zero in the weak operator topology.

Following Brunel and Sucheston~\cite{BS}, we say that a basic sequence
$(e_i)$ is \emph{equal signs additive} if replacing two consecutive
coefficients $a_j,a_{j+1}$ of a finite linear combination by
$a_j+a_{j+1},0$ leaves its norm unchanged whenever $a_ja_{j+1}\geq0$.

By a theorem of Brunel and Sucheston (see \cite[Theorem~2.3]{OR}),
if a Banach space is nonreflexive, then a space with an equal signs
additive basis is finitely representable in it. Every equal signs
additive basis is \emph{spreading}, that is, inserting zeros among
the coefficients leaves the norm unchanged. Moreover, it is
\emph{subadditive}, meaning that merging two consecutive coefficients
cannot increase the norm, regardless of their signs
\cite[Lemma~2.2]{OR}.

\begin{proposition}\label{reflexive}
$X$ is reflexive.
\end{proposition}
\begin{proof}
Suppose otherwise. By the theorem of Brunel and Sucheston, a space
with a normalized equal signs additive basis $(f_i)$ is finitely
representable in $X$. We shall need infinitely many available positions
between successive integers. To this end, define a norm on
$c_{00}(\Q)$ by
$$
    \Big\|\sum_{i=1}^m b_i e_{a_i}\Big\|
          =\Big\|\sum_{i=1}^m b_i f_i\Big\|
                 \qquad(a_1<\cdots<a_m,\ a_i\in\Q).
$$
The spreading property of $(f_i)$ makes this well defined. Since every
finite-dimensional subspace of $c_{00}(\Q)$ embeds isometrically
into $[f_i]$, the completion $Z$ is finitely representable in $X$.

For small $t>0$ we shall apply Lemma~\ref{estimatelemma} with
$\veps=t^2$ to a suitable vector $v\in Z$. We shall construct a
vector $w$ with $\|w-v\|=o(\|v\|)$ as $t\downarrow0$ for which
the same estimate holds as on the resulting subspace $Y$, namely
$$
    \|w-tv\|\geq(1-t^2)\|w\|.
$$
This will contradict the triangle inequality.

An extreme point argument will give us a vector $z\in Y$ whose
coefficients agree with those of $tv$ on most pairs. Between the
entries of each such pair $(t,-t)$ we insert $1-t$ and $-(1-t)$.
By equal signs additivity and spreading, the resulting block reduces
to $(1,-1)$, and after subtracting $tv$ it reduces to
$(1-t,-(1-t))$. We can choose the positions of the inserted
coefficients so that their images nearly cancel in $Z/Y$.
Finite cotype will allow us to control the exceptional pairs.

\newpage
\enlargethispage{\baselineskip}
\noindent\textit{A cotype estimate.}
Put
$$
 d_i=e_{2i-1}-e_{2i},\qquad
 \phi(n)=\Big\|\sum_{i=1}^n d_i\Big\|,
$$
with $\phi(0)=0$. By subadditivity, deleting a pair $(1,-1)$
does not increase the norm. Thus, by the spreading property, every
subsum of $\sum_{i=1}^n d_i$ has norm at most $\phi(n)$. Every
signed sum is the difference of two such subsums, so by convexity
$$
 \Big\|\sum_{i=1}^n a_i d_i\Big\|\leq 2\phi(n)
                                    \qquad(|a_i|\leq1).
$$

By Proposition~\ref{indices}, $Z$ has cotype $q$ for some $q<\infty$.
Fix $1\leq\ell\leq n$ and put $m=\lfloor n/\ell\rfloor$.
Divide the first $m\ell$ terms of $(d_i)$ into $m$ successive blocks
of length $\ell$, and denote their sums by $u_1,\ldots,u_m$.
By spreading, each $u_j$ has norm $\phi(\ell)$. By \eqref{type}
and the preceding estimate,
\begin{equation}\label{ratio}
 m^{1/q}\phi(\ell)
 \leq D_q\left(\E\Big\|\sum_{j=1}^m\epsilon_j u_j\Big\|^2\right)^{1/2}
 \leq 2D_q\phi(n).
\end{equation}
It follows that $\phi(\ell)=o(\phi(n))$ whenever $\ell=o(n)$.

\smallskip
\noindent\textit{Choosing the coefficients.}
Fix $0<t<1/2$ and let $r$ be given by Lemma~\ref{estimatelemma}
with $\veps=t^2$. Choose an integer $n$ such that $nt\geq r+1$
and put
$$
    v=\sum_{i=1}^n d_i.
$$
There exists a subspace $Y$ of $Z$ of codimension at most $r$
such that
$$
    \|u-tv\|\geq(1-t^2)\|u\|\qquad(u\in Y).
$$
Here $Y$ may depend on $v$, whereas $r$ depends only on $t$.

We seek a vector $z=\sum_{i=1}^n c_i d_i\in Y$ with $|c_i|\leq1$
and $c_i=t$ for most $i$. To this end, take an extreme point
$c=(c_i)_{i=1}^n$ of the polytope
$$
 \Big\{c\in[-1,t]^n:\ \sum_{i=1}^n c_i=0,\quad
                           \sum_{i=1}^n c_i d_i\in Y\Big\},
$$
which contains zero. As in the proof of Lemma~\ref{triplelemma},
at most $r+1$ coordinates of $c$ lie strictly between $-1$ and $t$,
since the two constraints impose at most $r+1$ independent linear
equations.

Call the $i$-th pair exceptional if $c_i\ne t$, and let $\ell$ be
the number of exceptional pairs. Since each coordinate equal to $-1$
contributes at least one to $\sum_i(t-c_i)$, we have
$$
    \ell\leq r+1+\sum_{i=1}^n(t-c_i)=r+1+nt\leq2nt.
$$
Hence, by \eqref{ratio}, $\phi(\ell)=o(\phi(n))$ as $t\downarrow0$.

\newpage
\noindent\textit{Inserting the additional coefficients.}
Let
$$
    A=\{1\leq i\leq n:c_i=t\},\qquad
    w=z+(1-t)\sum_{i\in A}d_i.
$$
For each $i\in A$ choose rational numbers
$2i-1<a_i<b_i<2i$ and put
$$
    y=z+(1-t)\sum_{i\in A}(e_{a_i}-e_{b_i}).
$$
For $i\in A$, the corresponding coefficients of $y$ and $y-tv$
are, respectively,
$$
    (t,1-t,-(1-t),-t)\qquad\text{and}\qquad
    (0,1-t,-(1-t),0).
$$
By equal signs additivity and spreading,
$$
    \|y\|=\|w\|,\qquad \|y-tv\|=\|w-tv\|.
$$

Let $Q:Z\to Z/Y$ be the quotient map. Since the unit ball of $Z/Y$
is compact and each interval $(2i-1,2i)$ contains infinitely many
rationals, we can make each $\|Q(e_{a_i}-e_{b_i})\|$ arbitrarily
small. As $z\in Y$, we can therefore make $\operatorname{dist}(y,Y)$
arbitrarily small. As in the proof of Lemma~\ref{estimatelemma},
$$
    (1-t^2)\|y\|\leq\|y-tv\|+2\operatorname{dist}(y,Y).
$$
Since both norms are independent of the choices of $a_i,b_i$,
it follows that
$$
    (1-t^2)\|w\|\leq\|w-tv\|.
$$

\smallskip
\noindent\textit{Conclusion.}
Since
$$
    w-v=\sum_{i\notin A}(c_i-1)d_i
$$
and $|c_i-1|\leq 2$, the multiplier estimate, spreading and
\eqref{ratio} give
$$
    \|w-v\|\leq4\phi(\ell)=o(\|v\|).
$$
However,
\begin{align*}
    (1-t^2)\|w\|&\leq\|w-tv\|\\
                 &\leq(1-t)\|w\|+t\|w-v\|,
\end{align*}
and hence
$$
    (1-t)\|w\|\leq\|w-v\|.
$$
This contradicts $\|w\|\sim\|v\|$ as $t\downarrow0$.
\end{proof}

In fact, $X$ is superreflexive, since a nonreflexive space finitely
representable in $X$ would, by the same theorem of Brunel and Sucheston
and the transitivity of finite representability, yield a space with
an equal signs additive basis finitely representable in $X$.

\newpage
\section{The parallelogram identity}\label{rotations}

Given a finite-dimensional subspace $F$ of $X$, we want to choose
$g\in G$ so that the map $(u,v)\mapsto u+gv$ embeds $F\oplus_2 F$
in $X$ with distortion arbitrarily close to one.

A net $(T_\alpha)$ in $\B(X)$ converges to $T$ in the weak operator
topology if $f(T_\alpha x)\to f(Tx)$ for all $x\in X$ and $f\in X^*$.
We use nets throughout this section since we do not assume that $X$
is separable.

\begin{lemma}\label{null}
There exists a net $(g_\alpha)$ in $G$ such that
\begin{equation}\label{both}
       g_\alpha\longrightarrow0,\qquad g_\alpha^{-1}\longrightarrow0
                         \quad\hbox{in the weak operator topology}.
\end{equation}
\end{lemma}
\begin{proof}
By Proposition~\ref{reflexive}, the closed unit ball of $\B(X)$ is
compact in the weak operator topology. Indeed, for each $x\in X$ the
possible images of $x$ lie in the weakly compact ball $\|x\|B_X$,
and a pointwise weak limit of contractions is a linear contraction.

Let $\mathcal S$ be the closure of $\{(g,g^{-1}):g\in G\}$ in the
product of the weak operator topologies. Then $\mathcal S$ is compact
and closed under interchange of the coordinates. By separate continuity
of multiplication it is a semigroup under
$$
                     (A,B)(C,D)=(AC,DB).
$$
For each $x\in X$, zero belongs to the weak closure of $Gx$.
Indeed, every weak neighbourhood of zero contains a subspace of
finite codimension, which meets $\|x\|S_X$, and $Gx$ is norm dense
in this sphere. Thus $Ax=0$ for some $(A,B)\in\mathcal S$.
If $A$ already annihilates a finite list of vectors, we can add $u$
to the list by choosing $(C,D)\in\mathcal S$ with $CAu=0$ and
taking the product $(C,D)(A,B)$.

By compactness and the finite intersection property, $\mathcal S$
contains $(0,B)$ for some $B$. It also contains $(B,0)$ and hence
their product $(0,0)$.
\end{proof}

A related result of Dilworth and Randrianantoanina \cite[Lemma~2.1]{DR}
concerns infinite-dimensional almost transitive subspaces of spaces
with a Schauder basis. Each unit vector in the subspace can be
paired with a vector in it having arbitrarily small projection onto
a prescribed initial segment of the basis, giving an almost isometric
copy of $\ell_2^2$. Here a single net of isometries works for all pairs.

\begin{proposition}\label{sum}
For every net $(g_\alpha)$ in $G$ satisfying \eqref{both} we have
\begin{equation}\label{euclidean}
   \lim_\alpha\|u+g_\alpha v\|^2=\|u\|^2+\|v\|^2
                         \qquad(u,v\in X).
\end{equation}
\end{proposition}

\begin{proof}
Fix $u,v\in S_X$ and $a,b>0$ with $a^2+b^2=1$. Passing to a subnet,
suppose that $\|au+bg_\alpha v\|\to C$. We show that $C=1$.
Note that $C\ge a$ by weak lower semicontinuity of the norm.

\pagebreak[3]
By iterating this two-term sum we obtain a limiting norm of $C^k$
after $k$ steps. We arrange that, after applying isometries, any one
summand is fixed while the others tend weakly to zero. By \eqref{opial},
deleting terms cannot increase the limiting norm. Changing signs
will then cost at most a factor of two, independent of $k$. Taking
$k$-th roots eliminates the type and cotype constants before we let
$p$ and $q$ tend to two.

Fix $e\in S_X$. We claim that for each $k\ge0$, with $d=2^k$, there
are scalars $c_1,\ldots,c_d$ with $\sum_i c_i^2=1$ and a net of
$d$-tuples $(U_1,\ldots,U_d)$ in $G^d$ such that
\begin{equation}\label{power}
      \Big\|\sum_i c_i U_i e\Big\|\longrightarrow C^k,\qquad
      U_i^{-1}U_j\longrightarrow0\quad (i\ne j),
\end{equation}
where the second limit is in the weak operator topology. We omit the
net index.

For $k=0$ take $U_1=I$ and $c_1=1$. Suppose the claim holds for $k$.
Choose a tuple from \eqref{power} and put $s=\sum_i c_i U_i e$.
We may assume $s\ne0$ since $C>0$. Given $\eta>0$, choose $R,S\in G$
such that
$$
      \Big\|R\frac{s}{\|s\|}-u\Big\|<\eta,\qquad
      \Big\|S\frac{s}{\|s\|}-v\Big\|<\eta.
$$
Put $H_\alpha=R^{-1}g_\alpha S$. For the next step take the two lists
$$
      (U_i)_{i=1}^d,\quad (H_\alpha U_i)_{i=1}^d
         \qquad\hbox{with coefficients}\qquad
      (ac_i)_{i=1}^d,\quad (bc_i)_{i=1}^d .
$$
The sum of the squares of the new coefficients is still one.
The new vector is $as+bH_\alpha s$, and applying $R$ gives
$$
   \left|\frac{\|as+bH_\alpha s\|}{\|s\|}
                -\|au+bg_\alpha v\|\right|\le(a+b)\eta.
$$
Within each list the products in \eqref{power} are unchanged.
For the fixed tuple and fixed $R,S$, each product between the lists
has the form
$$
               U_i^{-1}R^{-1}g_\alpha S U_j
$$
or its inverse. This is where we need both limits in \eqref{both}.
They imply that all these products tend to zero in the weak
operator topology.

Thus, given a tolerance for the first limit in \eqref{power} and a weak
operator neighbourhood of zero for the second, we first choose the
old tuple, then $R,S$ with $\eta$ sufficiently small, and finally
$\alpha$ far enough along the subnet. Directing these choices by
decreasing tolerances and shrinking neighbourhoods proves the claim
for $k+1$.

Fix $k$. Passing to a subnet we may assume that the limits
$$
       L(\theta)=\lim\Big\|\sum_{i=1}^d\theta_i c_i U_i e\Big\|,
                   \qquad \theta\in\{-1,0,1\}^d,
$$
exist simultaneously.

If $\theta'$ is obtained from $\theta$ by setting its $j$-th coordinate
equal to zero, then $L(\theta')\le L(\theta)$. Indeed, on applying
$U_j^{-1}$ to both sums, the shorter one becomes
$$
                   \sum_{i\ne j}\theta_i c_i U_j^{-1}U_i e,
$$
which is bounded and weakly null by \eqref{power}. The other sum
differs from it by the fixed vector $\theta_jc_j e$, so we can apply
\eqref{opial}.

Write $\mathbf 1=(1,\ldots,1)$ and let $\sigma\in\{-1,1\}^d$.
Split the indices into those for which $\sigma_i=1$ and those for which
$\sigma_i=-1$. By repeated deletion each of the two partial sums has
limiting norm bounded by both $L(\mathbf 1)$ and $L(\sigma)$, since
reversing all the signs on either part preserves its norm. Applying
the triangle inequality to the sum and the difference of the two
parts, we get
$$
             C^k/2\le L(\sigma)\le2C^k.
$$
Fix $1<p<2<q<\infty$. By Proposition~\ref{indices} we may apply
\eqref{type} to $(c_iU_i e)_{i=1}^d$.
For fixed $k$ the expectation is a finite average, so we may pass to
the limit. Since $\|(c_i)\|_2=1$ and $d=2^k$, we obtain
$$
        \frac{1}{2D_q}\,2^{k(1/q-1/2)}
             \le C^k\le 2T_p\,2^{k(1/p-1/2)}.
$$
Take $k$-th roots and let $k$ tend to infinity. This gives
$$
                2^{1/q-1/2}\le C\le2^{1/p-1/2}.
$$
Letting $p$ and $q$ tend to two now gives $C=1$. Since this holds for
every convergent subnet of the scalar net, the whole net converges
to one. Homogeneity gives \eqref{euclidean}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{geometric}]
Fix a finite-dimensional subspace $F$ of $X$ and take $(g_\alpha)$ as
in Lemma~\ref{null}. Consider the maps
$$
 V_\alpha:F\oplus_2 F\longrightarrow X,\qquad
                 V_\alpha(u,v)=u+g_\alpha v.
$$
By Proposition~\ref{sum}, $\|V_\alpha(u,v)\|\to1$ for each $(u,v)$
in the unit sphere of $F\oplus_2 F$. The convergence is uniform on
this sphere by compactness, since $\|V_\alpha\|\le\sqrt2$.

It follows that $F\oplus_2 F$ embeds in $X$ with distortion at most
$1+\eta$ for every $\eta>0$. Repeating the argument with the image
of the preceding embedding gives an embedding of $\ell_2^{2^k}(F)$
in $X$ with distortion at most $(1+\eta)^k$. Indeed, the direct sum
of two copies of the same embedding, with the Euclidean sum norm on
both sides, preserves its distortion. Given $n$, fix $k$ with $2^k\ge n$
and let $\eta$ decrease to zero. Thus $\ell_2^n(F)$ is finitely
representable in $X$ for every $n$.

Lemma~\ref{triplelemma} now gives the parallelogram identity on every
plane in $X$. This completes the proof of Theorem~\ref{geometric}.
\end{proof}

\begin{remark}
The real case of Theorem~\ref{geometric} already gives the complex
analogue of Talponen's theorem. Let $X$ be as in Theorem~\ref{geometric},
over $\mathbb C$. Suppose that for each $\veps>0$ there is a
complex-linear projection $P$ of $X$ onto a complex hyperplane $Y$
with $\|P\|\le1+\veps$. Since $Y$ has real codimension two, choosing
$x\in S_{\ker P}$ gives a real hyperplane $Z=Y\oplus_{\R}\R x$ in
$X_{\R}$. The restriction $P|_Z$ projects $Z$ onto its hyperplane
$Y$ with norm at most $1+\veps$. Thus the underlying real space
$X_{\R}$ satisfies (ii) and is itself asymptotically transitive.
The real case gives the parallelogram identity, and complex
polarization yields the conclusion for $X$.
\end{remark}

\section{Further consequences}\label{consequences}
\subsection{Compact operators}\label{compactops}

Mart\'in \cite{M} defined the Daugavetian index of $X$ as the
largest constant $c\ge0$ such that
$$
          \|I-K\|\ge1+c\|K\|\qquad(K\in\K(X)).
$$
He showed that every infinite-dimensional Banach space admits an
equivalent norm with Daugavetian index zero \cite[Corollary~9]{M}.
It follows from Theorem~\ref{gap} that if $X$ is asymptotically
transitive, then its Daugavetian index is zero if and only if $X$
is linearly isometric to a Hilbert space.

For $T\in\B(X)$ let $V(T)=\{f(Tu):u\in S_X,\,f\in S_{X^*},\,f(u)=1\}$.
For $X$ as in Theorem~\ref{gap}, Mart\'in's characterization of the
Daugavetian index \cite[Proposition~1]{M} gives
$$
     \sup\operatorname{Re} V(T)\ge c_X\|T\|\qquad(T\in\K(X)).
$$

Recall that $T\in\B(X)$ is \emph{dissipative} if
$\operatorname{Re}\lambda\le0$ for every $\lambda\in V(T)$.
If $X$ is complex, $T$ is \emph{Hermitian} if $V(T)\subset\R$.

\begin{corollary}\label{dissipative}
Let $X$ be an asymptotically transitive Banach space.
The following are equivalent.
\begin{enumerate}
\item $X$ is linearly isometric to a Hilbert space.
\item $X$ admits a nonzero compact dissipative operator.
\end{enumerate}
If $X$ is complex, these conditions are also equivalent to
\begin{enumerate}
\setcounter{enumi}{2}
\item $X$ admits a nonzero compact Hermitian operator.
\end{enumerate}
\end{corollary}

\begin{proof}
If $X$ is a Hilbert space and $P$ is a rank-one orthogonal projection,
then $-P$ is dissipative and, in the complex case, $P$ is Hermitian.
Conversely, if $X$ is not isometric to a Hilbert space, the preceding
estimate gives
$$
      \sup\operatorname{Re} V(T)\ge c_X\|T\|>0
$$
for every nonzero compact operator $T$. This rules out (ii).
In the complex case, (iii) implies (ii), since $iT$ is dissipative
whenever $T$ is Hermitian.
\end{proof}

Kalton and Wood \cite[Theorem~6.4]{KW} proved that a convex-transitive
complex Banach space admitting a rank-one Hermitian projection is
linearly isometric to a Hilbert space. In the almost transitive
setting, Corollary~\ref{dissipative} shows that it suffices to assume
the existence of a nonzero compact Hermitian operator.

Recall that a Banach space $X$ has the \emph{unconditional metric
compact approximation property} if there exists a net $(K_\alpha)$
of compact operators on $X$ such that
$$
   K_\alpha x\longrightarrow x\quad(x\in X),
   \qquad \limsup_\alpha\|I-2K_\alpha\|\le1.
$$
Recall also that a closed subspace $E$ of a Banach space $F$ is an
\emph{$M$-ideal} in $F$ if there exists a projection $Q:F^*\to E^\perp$
such that
$$
   \|h\|=\|Qh\|+\|h-Qh\|\qquad(h\in F^*).
$$

\begin{corollary}\label{mideal}
Let $X$ be an asymptotically transitive space.
Suppose that a net $(K_\alpha)$ in $\K(X)$ satisfies
$$
   \limsup_\alpha\|I-K_\alpha\|\le1
   \qquad\text{and}\qquad
   \limsup_\alpha\|K_\alpha\|>0.
$$
Then $X$ is linearly isometric to a Hilbert space. In particular, this
holds if $X$ has the unconditional metric compact approximation
property or if $\K(X)$ is an $M$-ideal in $\B(X)$.
\end{corollary}
\begin{proof}
If $X$ were not isometric to a Hilbert space, \eqref{linear}
would give $\|K_\alpha\|\to0$.
If $X$ has the unconditional metric compact approximation property,
apply the first assertion to the net $(2K_\alpha)$, where
$(K_\alpha)$ is as in the definition. Since $K_\alpha\to I$ strongly,
$\liminf_\alpha\|2K_\alpha\|\ge2$. Finally, if $\K(X)$ is an
$M$-ideal in $\B(X)$, then $X$ has the unconditional metric compact
approximation property by \cite[Theorem~2.1]{W}.
\end{proof}

\subsection{The non-strict Opial condition}\label{opialsec}

A Banach space $X$ satisfies the \emph{non-strict Opial condition}
\cite[p.~185]{S} if for every weakly null sequence $(z_n)$ in $X$
and every $w\in X$,
\begin{equation}\label{sequence}
                 \liminf_n\|z_n\|\le\liminf_n\|z_n+w\|.
\end{equation}
This inequality already appears in Opial \cite[Lemma~3]{O}.
The Opial condition requires strict inequality whenever $w\ne0$.

In Lemma~\ref{estimatelemma} we deduced \eqref{opial}, the
corresponding inequality for bounded weakly null nets, from
\eqref{orth} and almost transitivity. Conversely, if \eqref{opial}
holds at a single unit vector $x$, then \eqref{orth} holds with
this same $x$ for every $0<\veps<1$ and a suitable subspace $Y$
of finite codimension. This implication requires no transitivity
assumption.

\newpage
\enlargethispage{1.35\baselineskip}
\begin{lemma}\label{onepoint}
Let $X$ be a Banach space and fix $x\in S_X$. The following are
equivalent.
\setlength{\leftmargini}{24pt}
\begin{enumerate}
\item For every bounded weakly null net $(z_\alpha)$ in $X$,
$$
       \liminf_\alpha\|z_\alpha\|
           \le\liminf_\alpha\|z_\alpha+x\|.
$$
\item For every $0\!<\!\veps\!<\!1$ there exists a subspace $Y$ of finite
codimension in $X$ such~that
$$
       \|y+tx\|\ge(1-\veps)\|y\|
                \qquad(y\in Y,\ t\ \text{a scalar}).
$$
\end{enumerate}
If $X$ contains no isomorphic copy of $\ell_1$, it suffices in
{\rm(i)} to consider sequences.
\end{lemma}
\begin{proof}
Suppose (ii) holds and fix $\veps$ and $Y$ as in (ii). As in the
proof of Lemma~\ref{estimatelemma},
$$
      (1-\veps)\|z\|\le\|z+x\|+2\operatorname{dist}(z,Y)
                                      \qquad(z\in X).
$$
Since $X/Y$ is finite dimensional, $\operatorname{dist}(z_\alpha,Y)\to0$
for every weakly null net $(z_\alpha)$ in $X$. Taking lower limits
and letting $\veps\downarrow0$ gives (i).

Conversely, suppose (ii) fails for some $0<\veps<1$. Put
$$
          D=\{z\in X:\|z+x\|<(1-\veps)\|z\|\}.
$$
Every subspace $Y$ of finite codimension in $X$ meets $D$.
Indeed, there exist $y\in Y$ and a nonzero scalar $t$ such that
$\|y+tx\|<(1-\veps)\|y\|$, and hence $y/t\in Y\cap D$.
Since every weak neighbourhood of zero contains a subspace of
finite codimension, zero belongs to the weak closure of $D$.

Since
$$
       \big|\|z\|-1\big|\le\|z+x\|<(1-\veps)\|z\|\qquad(z\in D),
$$
we have $1/2<\|z\|<1/\veps$ for every $z\in D$. Choose a net
$(z_\alpha)$ in $D$ converging weakly to zero. Then
$$
       \liminf_\alpha\|z_\alpha+x\|
       \le(1-\veps)\liminf_\alpha\|z_\alpha\|
       <\liminf_\alpha\|z_\alpha\|,
$$
contradicting (i).

If $X$ contains no isomorphic copy of $\ell_1$, every point in the
weak closure of a bounded subset of $X$ is the weak limit of a
sequence in that subset \cite[Theorem~5.1]{SW}. Hence the preceding
argument applies with a sequence in $D$.

For complex $X$, apply this result to the underlying real space,
which has the same weak topology. By Dor's complex version of
Rosenthal's theorem \cite{D}, if the underlying real space contains
a real copy of $\ell_1$, then $X$ contains a complex copy of $\ell_1$.
\end{proof}

Recall that $X$ has Kalton's \emph{property $(M)$} \cite{K} if for
every weakly null sequence $(z_n)$ and every $u,v\in X$ with
$\|u\|=\|v\|$,
$$
       \limsup_n\|z_n+u\|=\limsup_n\|z_n+v\|.
$$
Restricting this condition to $v=-u$ gives Sims' property \emph{WORTH}
\cite[p.~184]{S}, also called \emph{sequential asymptotic
unconditionality} by Cowell and Kalton \cite[Section~2]{CK}.
Equivalently, for every weakly null sequence $(z_n)$ in $X$ and
every $u\in X$,
$$
                 \|z_n+u\|-\|z_n-u\|\longrightarrow0.
$$
Cowell and Kalton call the corresponding condition for bounded
weakly null nets \emph{\mbox{asymptotic} unconditionality}.

Cabello S\'anchez, Ferenczi and Randrianantoanina
\cite[Problem~5.13]{CFR} ask whether the only (almost) transitive
spaces with property $(M)$ are Hilbert spaces. We give an affirmative
answer for spaces containing no isomorphic copy of $\ell_1$. In fact,
under this assumption, asymptotic transitivity and the non-strict
Opial inequality at a single nonzero vector suffice.

\enlargethispage{\baselineskip}
\begin{theorem}\label{opialequiv}
Let $X$ be an asymptotically transitive space containing no
isomorphic copy of $\ell_1$. The following are equivalent.
\setlength{\leftmargini}{24pt}
\begin{enumerate}
\item $X$ is linearly isometric to a Hilbert space.
\item $X$ has property $(M)$.
\item $X$ has property {\rm WORTH}.
\item $X$ satisfies the non-strict Opial condition.
\item There exists $w\ne0$ such that \eqref{sequence} holds for every
weakly null sequence $(z_n)$ in~$X$.
\end{enumerate}
If weakly null sequences are replaced by bounded weakly null nets
in (ii)--(v), the equivalences hold without the assumption on $\ell_1$.
\end{theorem}
\begin{proof}
In a Hilbert space,
$$
      \|z_n+u\|^2-\|z_n\|^2\longrightarrow\|u\|^2
$$
for every weakly null sequence $(z_n)$ and every $u\in X$, which
gives (i) $\Rightarrow$ (ii).

For the implications (ii) $\Rightarrow$ (iii) $\Rightarrow$ (iv),
see \cite[Proposition~2.1]{GS}. Indeed, (iii) follows by taking
$v=-u$ in the definition of property $(M)$, and (iii) gives
$$
      2\|z_n\|\le\|z_n+w\|+\|z_n-w\|=2\|z_n+w\|+o(1),
$$
whence (iv). Clearly, (iv) implies (v).

Suppose now that (v) holds. By homogeneity we may assume that
$\|w\|=1$. Since $X$ contains no isomorphic copy of $\ell_1$,
Lemma~\ref{onepoint} yields condition (iii) of
Theorem~\ref{geometric} with $x=w$. Consequently, $X$ is linearly
isometric to a Hilbert space.

For bounded weakly null nets the same proof applies, since
Lemma~\ref{onepoint} requires no assumption on $\ell_1$ in this case.
\end{proof}

In a space with the Schur property every weakly null sequence is
norm null, so conditions (ii)--(v) of Theorem~\ref{opialequiv} hold
automatically. Thus an infinite-dimensional Schur space admitting an
almost transitive norm would give a negative answer to
\cite[Problem~5.13]{CFR}. The existence of an asymptotically
transitive norm on such a space would already preclude removing
the assumption on $\ell_1$ from the sequential version of
Theorem~\ref{opialequiv}.

\newpage
\enlargethispage{\baselineskip}
\noindent\textbf{Declaration on the use of AI.}
All proofs in this paper were generated by ChatGPT (Astra 6.3, OpenAI)
through an extended series of interactive conversations with the author.
The author steered the investigation by formulating and refining
research questions and suggesting directions to pursue. ChatGPT also
prepared the initial draft of the manuscript and assisted the author
with subsequent revisions that simplified proofs and improved exposition.


\begin{thebibliography}{CFR}
\setlength{\baselineskip}{11pt}
\bibitem[BGR]{BGR} J. Becerra Guerrero and A. Rodr\'iguez-Palacios,
\href{https://matematicas.unex.es/~extracta/Vol-17-1/17j1bece.pdf}{\textit{Transitivity of the norm on Banach spaces}},
Extracta Math. \textbf{17} (2002), 1--58.

\bibitem[BL]{BL} Y. Benyamini and P. K. Lin,
\textit{An operator on $L^p$ without best compact approximation},
Israel J. Math. \textbf{51} (1985), 298--304.

\bibitem[BS]{BS} A. Brunel and L. Sucheston,
\textit{Equal signs additive sequences in Banach spaces},
J. Funct. Anal. \textbf{21} (1976), 286--304.

\bibitem[CFR]{CFR}
F. Cabello S\'anchez, V. Ferenczi and B. Randrianantoanina,
\textit{On Mazur rotations problem and its multidimensional versions},
S\~ao Paulo J. Math. Sci. \textbf{16} (2022), 406--458.

\bibitem[CK]{CK} S. R. Cowell and N. J. Kalton,
\href{https://doi.org/10.1093/qmath/han036}{\textit{Asymptotic unconditionality}},
Quart. J. Math. \textbf{61} (2010), 217--240.

\bibitem[DR]{DR} S. J. Dilworth and B. Randrianantoanina,
\href{https://doi.org/10.1016/j.jfa.2014.11.021}{\textit{On an isomorphic Banach--Mazur rotation problem and maximal norms in Banach spaces}},
J. Funct. Anal. \textbf{268} (2015), 1587--1611.

\bibitem[D]{D} L. E. Dor,
\textit{On sequences spanning a complex $\ell_1$ space},
Proc. Amer. Math. Soc. \textbf{47} (1975), 515--516.

\bibitem[FR]{FR} V. Ferenczi and C. Rosendal,
\textit{On isometry groups and maximal symmetry},
Duke Math. J. \textbf{162} (2013), 1771--1831.

\bibitem[GS]{GS} J. Garc\'ia Falset and B. Sims,
\textit{Property $(M)$ and the weak fixed point property},
Proc. Amer. Math. Soc. \textbf{125} (1997), 2891--2896.

\bibitem[K]{K} N. J. Kalton,
\textit{$M$-ideals of compact operators},
Illinois J. Math. \textbf{37} (1993), 147--169.

\bibitem[KW]{KW} N. J. Kalton and G. V. Wood,
\href{https://doi.org/10.1017/S0305004100052506}{\textit{Orthonormal systems in Banach spaces and their applications}},
Math. Proc. Cambridge Philos. Soc. \textbf{79} (1976), 493--510.

\bibitem[M]{M} M. Mart\'in,
\textit{The Daugavetian index of a Banach space},
Taiwanese J. Math. \textbf{7} (2003), 631--640.

\bibitem[MP]{MP} B. Maurey and G. Pisier,
\textit{S\'eries de variables al\'eatoires vectorielles ind\'ependantes
et propri\'et\'es g\'eom\'etriques des espaces de Banach},
Studia Math. \textbf{58} (1976), 45--90.

\bibitem[O]{O} Z. Opial,
\href{https://doi.org/10.1090/S0002-9904-1967-11761-0}{\textit{Weak convergence of the sequence of successive approximations for nonexpansive mappings}},
Bull. Amer. Math. Soc. \textbf{73} (1967), 591--597.

\bibitem[OR]{OR} M. I. Ostrovskii and B. Randrianantoanina,
\textit{A new approach to low-distortion embeddings of finite metric
spaces into non-superreflexive Banach spaces},
J. Funct. Anal. \textbf{273} (2017), 598--651.

\bibitem[R]{R} B. Randrianantoanina,
\textit{A note on the Banach--Mazur problem},
Glasgow Math. J. \textbf{44} (2002), 159--165.

\bibitem[S]{S} B. Sims,
\href{https://maths.anu.edu.au/files/CMAProcVol20-Sims.pdf}{\textit{Orthogonality and fixed points of nonexpansive maps}},
Proc. Centre Math. Anal. Austral. Nat. Univ. \textbf{20} (1988), 178--186.

\bibitem[SW]{SW} G. Schl\"uchtermann and R. F. Wheeler,
\textit{The Mackey dual of a Banach space},
Note Mat. \textbf{11} (1991), 273--287.

\bibitem[T]{T} J. Talponen,
\textit{Asymptotically transitive Banach spaces},
in \textit{Banach Spaces and Their Applications in Analysis},
B. Randrianantoanina and N. Randrianantoanina (eds.),
de Gruyter, Berlin, 2007, 423--438.
\href{https://arxiv.org/abs/math/0610547}{arXiv:math/0610547}.

\bibitem[Ta]{Ta} T. Tanaka,
\textit{Convex-transitive norms with a nontrivial finite-rank isometry
are Hilbertian: Resolution of Cabello S\'anchez's problem},
\href{https://hexagonmath.org/2612.06067v1}{Hexagon 2612.06067v1}, December~22, 2026.

\bibitem[W]{W} D. Werner,
\textit{Nigel Kalton's work in isometrical Banach space theory},
\href{https://arxiv.org/abs/1103.3153}{arXiv:1103.3153} (2011).

\end{thebibliography}
\end{document}